\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}

\newcommand{\GL}{\operatorname{GL}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Frob}{\operatorname{Frob}}
\title{A fixed-prime height criterion and actual Hodge generation}
\author{An Ju}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a fixed prime \(p\), we give an arithmetic proof of the
asymptotic slope inequality in the \(p\)-isogeny class of an
abelian variety. The determinant of the actual Galois span
of a Pl\"ucker line gives the mean Hodge weight of that span.
The resulting equality criterion is stability under the
normal subgroup generated by the actual local Hodge
cocharacters. This replaces a paired-conjugacy argument
inside a Mumford--Tate group. Using the integral height and
compactness results of Kisin--Mocz, bounded-height
finiteness in a fixed-\(p\) isogeny class is equivalent to
descent of every rational plane stable under this normal
subgroup. A graph argument on the square of the abelian
variety identifies this finiteness property for the square,
or for every fixed power, with actual cocharacter
generation. An exact division-block criterion shows
that the square is unnecessary when the derived monodromy
has no anisotropic simple factor, hence at each sufficiently
large prime for a fixed abelian variety. The generation
condition can also be supplied by a conditional
zero-Hodge-profile test on the single actual word
\(\End(T_pA\otimes\mathbb Q_p)\) at one auxiliary crystalline place.
The mean-weight identity, the slope inequality and the
height theorem under Mumford--Tate hypotheses all have
direct precedents. We neither prove unconditional height
finiteness nor assert bounds uniform in \(p\).
\end{abstract}

\section{The arithmetic criterion}

Kisin--Mocz \cite{KM} prove a Northcott property for
the geometric isogeny class of an abelian variety under
the Mumford--Tate conjecture. Their introduction
(pp.~3--4 of the author manuscript) already identifies
actual Hodge cocharacter generation, a special case of
the unramified Fontaine--Mazur question, as the group
generation condition in their fixed-prime argument.
Their Proposition 2.4.11 states the asymptotic slope
inequality and gives its descent consequence under
Mumford--Tate. The proof uses the relation between
paired cocharacters in the Mumford--Tate group, an
open Galois image, and generation by the actual local
cocharacters. We give a determinant proof of the
inequality and a stability equality criterion inside
the actual arithmetic group. It uses the classical
mean-weight identity stated explicitly by Bella\"iche
\cite[Proposition 1.2]{Bellaiche}. We then apply
the fixed-prime part of Kisin--Mocz's argument;
none of their uniform estimates at large primes
are needed here.

Let \(A/K\) be an abelian variety of dimension \(g\)
over a number field, and fix one rational prime \(p\).
Put
\[
             V=T_pA\otimes_{\mathbb Z_p}\Q_p ,
        \qquad H=\overline{\rho(G_K)}^{\,\rm Zar}
             \subseteq\GL(V).
\]
Here \(\rho\) is the actual representation of
\(G_K=\operatorname{Gal}(\overline K/K)\).
By Faltings, its representation is semisimple
and \(H^0\) is reductive.
After a finite extension choose the base \(K\)
so that \(H\) is connected.
We may also assume semistable reduction after
a fixed finite extension as in the stable
Faltings-height construction. These changes
do not change the geometric \(p\)-primary
isogeny class or stable Faltings height.
The descent assertions below concern the
chosen connected base, not necessarily the
smaller field from which one started.

Use the homological convention: the Hodge--Tate
weight of the cyclotomic character is \(+1\),
and geometric Frobenius acts on \(\Q_p(1)\)
by \(q_v^{-1}\) at a good place \(v\nmid p\).
Here \(q_v=\#k(v)\).
We refer in this paper to pure weight \(w\)
when all complex absolute values of the
algebraic geometric Frobenius roots are
\(q_v^{-w/2}\). Thus \(V\) has pure weight \(1\)
in this convention, and its Hodge--Tate
weights are \(0,1\).

For every embedding
\(\tau:K\hookrightarrow\overline{\Q}_p\),
let \(\mu_\tau\) denote the actual Hodge--Tate
cocharacter of \(H_{\overline{\Q}_p}\),
up to algebraic conjugacy.
It comes from the local graded tensor
fiber functor on the category generated by
\(V\); we use the actual tensor-compatible
comparison, not a cocharacter having
only the correct dimensions in \(V\).
We retain all labelled embeddings,
including those inducing the same
completion. Let \(N\) be the closed
subgroup generated by all images of
these cocharacters and their
\(H_{\overline{\Q}_p}\)-conjugates.
It is normal and connected, hence
reductive in characteristic zero.
We freely extend scalars to
\(\mathbb C_p\) for the actual Hodge
gradings and incidences. Stability
of a \(\Q_p\)-plane under \(N\)
means stability after algebraic
scalar extension.

Let \(B\subset A[p^\infty]\) over
\(\overline K\) be a nonzero
\(p\)-divisible subgroup of height
\(r\), and put \(P=T_pB\otimes\Q_p
\subseteq V\).
Write \(\nu(B)\) for the limit of
the Kisin--Mocz global slopes
\(\nu(B[p^m])\), whose definition
and limit formula are recalled
below.

\begin{theorem}\label{main}
For every such \(B\), one has
\(\nu(B)\leq 1/2\).
Equality holds if and only if
\(P_{\overline{\Q}_p}\) is \(N\)-stable.
\end{theorem}

Write \(\mathcal N_p(A)\) for the property that, for
every real \(b\), the abelian varieties over \(\overline K\),
\(p\)-primary isogenous to \(A\) and of stable Faltings
height at most \(b\), represent finitely many geometric
isomorphism classes.

\begin{theorem}\label{height}
With the connected base and fixed prime as above:
\begin{enumerate}
\item \(\mathcal N_p(A)\) holds if and only if every
\(\Q_p\)-plane \(P\subseteq V\) whose scalar extension is
\(N\)-stable is \(H\)-stable.
\item The following are equivalent:
\(N=H_{\overline{\Q}_p}\);
\(\End_N(V_{\overline{\Q}_p})=\End_{H_{\overline{\Q}_p}}(V_{\overline{\Q}_p})\);
\(\mathcal N_p(A^2)\);
\(\mathcal N_p(A^m)\) for every \(m\geq1\).
In fact \(\mathcal N_p(A^m)\) for any single \(m\geq2\)
is equivalent to these conditions.
\item Write the rational commutant
\(E=\End_N(V)\subseteq\End_{\Q_p}(V)\) as
\(\prod_i M_{m_i}(D_i)\), with \(D_i\) division algebras.
Then \(\mathcal N_p(A)\) holds if and only if the
conjugation action of \(H\) is trivial on each block
with \(m_i\geq2\). If \(H^{\rm der}\) has no anisotropic
almost-simple \(\Q_p\)-factor, then \(\mathcal N_p(A)\)
also is equivalent to the conditions in part (2).
In particular, for fixed \(A/K\), this equivalence holds
at \emph{each} sufficiently large prime separately.
\end{enumerate}
\end{theorem}

In the second part it already suffices that every
actual irreducible row of \(\End(V_{\overline{\Q}_p})\)
having zero Hodge--Tate profile at every labelled
embedding be trivial. A conditional test for this
input from one tensor word is recalled in Section~\ref{reciprocal}.

The rational-plane restriction in the first part is
essential for the argument: these are actual subspaces
of the rational Tate module. We do not replace them
by arbitrary planes over an algebraic closure.
At a prime with anisotropic derived factors we do not
assert that \(\mathcal N_p(A)\) alone forces generation;
part (3) identifies the precise rational-plane test.
The endomorphism gate is a direct plane-descent
criterion, not a claim of a different strictly weaker
generation property in the geometric setting.
Faltings identifies the commutant of actual Galois
monodromy; this is not by itself an identification
of the commutant of \(N\).

\section{The determinant of the actual Pl\"ucker span}

We first recall a classical
weight identity in the chosen
sign convention.

\begin{lemma}\label{mean}
Let \(U\) be a \(d\)-dimensional
\(\Q_p\)-linear representation
of \(G_K\), de Rham over the
coefficient places, unramified
almost everywhere, and pure
of weight \(w\).
If \(k_\tau\) is the sum of
its labelled Hodge--Tate weights
at \(\tau\), then
\[
       \sum_{\tau:K\hookrightarrow\overline{\Q}_p}
            k_\tau=[K:\Q]\,d w/2.                  \tag{1}
\]
\end{lemma}

This is precisely the mean-weight
relation of Bella\"iche
\cite[Lemma 1.1 and Proposition
1.2]{Bellaiche}, after translating
both weight signs to our convention:
his convention assigns weight
\(-2\) to \(\Q_p(1)\), with
arithmetic Frobenius and
Hodge--Tate weight \(-1\)
(see his \S1.2 and Exercise 1.3).
Reversing both signs gives
(1). The classical induction
and determinant proof is short.

\begin{proof}
Let \(\chi=\det U\), a rank-one
de Rham character, pure of
weight \(dw\). Form over \(\Q\)
the rank-one character
\[
       D_\chi=
       \frac{\det\Ind_{G_K}^{G_{\Q}}\chi}
            {\det\Ind_{G_K}^{G_{\Q}}1}.
\]
The denominator is a finite
permutation-sign character.
At \(p\), the local Mackey
decomposition gives induction
from each \(K_v\), \(v\mid p\).
These inductions are de Rham:
after restriction to a common
finite Galois local extension
they are direct sums of
restricted conjugate de Rham
characters, and de Rham descends
along finite extensions.
For a \(\Q_p\)-linear character,
the local de Rham filtered line
has a single filtration jump;
the local induction repeats
its Hodge--Tate weight
\([K_v:\Q_p]\) times.
Equivalently these repetitions
are the labels of the embeddings
of \(K_v\).
Consequently the Hodge--Tate
weight of \(D_\chi\) is
\(m=\sum_\tau k_\tau\).

At a rational prime \(q\ne p\)
outside the finite ramification
and support sets, the cycles of
geometric Frobenius on the
cosets of the induced
representation have lengths
\(f_v=[k(v):\mathbb F_q]\),
one cycle per \(v\mid q\).
The determinant with the
permutation sign removed is
\[
        D_\chi(\Frob_q)
                =\prod_{v\mid q}\chi(\Frob_v).
\]
All the factors are algebraic.
Purity and
\(\sum_{v\mid q} f_v=[K:\Q]\)
give complex absolute value
\(q^{-dw[K:\Q]/2}\).

On the other hand a rank-one
\(\Q_p\)-valued, almost everywhere
unramified, de Rham character
of \(G_{\Q}\) of Hodge--Tate
weight \(m\) is a finite
character times the \(m\)-th
cyclotomic power.
Indeed after removing that
power, local algebraicity
gives finite inertia at \(p\)
\cite[Appendix B, formula (B.1)
and Proposition B.3]{Conrad};
at the other finite places
local class field theory
also gives finite inertia.
Global class field theory
and ray class finiteness imply
the assertion for the resulting
zero-weight character.
The claimed absolute value is
therefore \(q^{-m}\), proving
(1).
\end{proof}

Apply this to the actual orbit
span of the Pl\"ucker line of
\(P\). For a nonzero vector
\(e\in\bigwedge^r P\) over
\(\Q_p\), put
\[
    U=\operatorname{span}_{\Q_p}
        \{\rho(\sigma)e:\sigma\in G_K\}
             \ \subseteq\ \bigwedge^r V,
          \qquad d=\dim_{\Q_p} U.
\]
This is a genuine subrepresentation
over \(\Q_p\), not a chosen
abstract subobject of a different
fiber functor. By density it
is \(H\)-stable and, after
scalar extension, is exactly
the \(H\)-span of the Pl\"ucker
line. All good Frobenius roots
of \(U\) are roots of the
algebraic mother polynomial,
hence are pure of weight \(r\).
The de Rham category is
stable under tensor operations
and subobjects.
Thus Lemma~\ref{mean} gives
\[
          \sum_\tau k_\tau(U)
                  =[K:\Q]\,dr/2.                 \tag{2}
\]

For each embedding \(\tau\)
choose an extension to \(\overline K\)
and use the actual grading
\[
 V_{\mathbb C_p}
       = V_{0,\tau}\oplus V_{1,\tau},
 \qquad F_\tau^1=V_{1,\tau}.
\]
Here the weight-one subspace
is the copy of
\(\operatorname{Lie}(A_\tau)\otimes
\mathbb C_p(1)\) under the
Hodge--Tate decomposition.
Write \(a_\tau\) for the smallest
weight of \(\mu_\tau\) occurring
on \(U_{\mathbb C_p}\).
For \(h\in H(\mathbb C_p)\),
the least weight of a nonzero
component of \(he\) in the
exterior grading is
\[
                  \dim(h P_{\mathbb C_p}
                               \cap F_\tau^1).
\]
To see this, take a basis of
the displayed intersection
and extend it by vectors
whose projections to the
weight-zero space are independent.
Their wedge has a nonzero
lowest-weight component of
precisely that intersection
dimension.
Since the translates of \(e\)
span \(U_{\mathbb C_p}\),
it follows that
\[
      a_\tau
        =\min_{h\in H(\mathbb C_p)}
                    \dim(hP_{\mathbb C_p}\cap F_\tau^1).
\]
The minimum holds on a
nonempty Zariski-open set:
nonvanishing of the lowest-weight
projection of \(he\) is such
a condition.

The least weight in a nonempty
finite multiset is at most the
mean. Summing this inequality
on the actual \(U\), and using
(2), gives
\[
       \sum_\tau a_\tau
             \ \leq\ \frac1d\sum_\tau k_\tau(U)
             \ =\ [K:\Q]\,r/2.                   \tag{3}
\]
Equality holds precisely when
each \(\mu_\tau\) acts on \(U\)
by a single scalar weight.
In particular no comparison
between complex-conjugate
embeddings or conjugacy of
two specified cocharacters
is required for (3).

\section{Global slopes and the equality case}

The local and global degree
inputs here are those of
Kisin--Mocz \cite[Proposition
2.2.13 and Lemma 2.3.4]{KM}.
For a finite subgroup
\(J\subset A[p^\infty]\)
over \(\overline K\), their
normalized local degree
\(\mu_v(J)\) lies in
\([0,1]\), and
\begin{align}
 \nu(J)
   &=\sum_{v\mid p}\frac{[K_v:\Q_p]}{[K:\Q]}
        \int_{G_K}\mu_v(\sigma J)\,d\sigma, \tag{4}\\
 h_F(A/J)-h_F(A)
   &=\log|J(\overline K)|
                        \bigl(1/2-\nu(J)\bigr). \tag{5}
\end{align}
The Haar measure has mass one.
Here \(h_F\) is the stable
Faltings height. The local
result for a \(p\)-divisible
subgroup \(B\) of height \(r\)
with Tate plane \(P\) gives
\[
 \lim_{m\to\infty}\mu_v(\sigma B[p^m])
       =\frac1r\dim\bigl(
             \rho(\sigma)P_{\mathbb C_p}\cap F_v^1\bigr).
\]
For this formula one uses an
extension to \(\overline K\)
of the chosen local embedding.
Bounded convergence gives the
limit of (4).

We explain why this limiting
average can be written over
all labelled embeddings
\(\tau:K\hookrightarrow
\overline{\Q}_p\) with equal
weights. There are
\([K_v:\Q_p]\) embeddings
inducing \(v\).
Any two embeddings inducing
the same place are conjugate
on \(K_v\) by a continuous
automorphism of
\(\overline{\Q}_p/\Q_p\).
It extends to \(\mathbb C_p\)
and preserves the valuation
and the functorial local
HT incidence calculation.
With extensions of the
embeddings to \(\overline K\),
one must additionally allow
a \(G_K\)-translate: their
images of \(\overline K\)
are the field of global
algebraic numbers inside
\(\overline{\Q}_p\), so after
the local conjugation two
extensions of the same
embedding differ by an
element of \(G_K\).
The corresponding translation
preserves the Haar integral.
Thus the integrals are equal
within each place, giving
the uniform labelled
average. This reasoning
requires no Galois assumption
on \(K/\Q\) and no continuity
of an abstract complex
comparison.

The actual compact group
\(\Gamma=\rho(G_K)\) is
Zariski dense in connected
\(H\); its Zariski density
persists after scalar
extension to \(\mathbb C_p\).
A proper closed algebraic
subset of \(H_{\mathbb C_p}\)
meets \(\Gamma\) in a
Haar-zero set.
For completeness, suppose
otherwise and choose an
irreducible closed subset
\(X\) of smallest dimension
with positive Haar measure
intersection \(S=X\cap\Gamma\).
Continuity of translations
in \(L^1\) for Haar measure
implies that \(S\cap\gamma S\)
has positive measure for
all \(\gamma\) in some
neighborhood of \(1\).
Not every such \(\gamma\)
can preserve \(X\) by left
translation: a neighborhood
contains an open subgroup,
whose finite index and the
connectedness of \(H\)
imply its Zariski density;
preservation under this
subgroup would make the
nonempty \(X\) all of \(H\).
Choose \(\gamma\) with
\(\gamma X\ne X\).
Then \(X\cap\gamma X\) has
smaller dimension and
positive-measure intersection,
a contradiction.
This argument does not
require openness of the
Galois image in all
\(H(\Q_p)\).

By this Haar-zero property
and the open minimum locus
in the previous section, the
generic intersection dimension
in the limiting formula (4)
is \(a_\tau\) for almost
every Galois element.
Pushing forward Haar
probability to the compact
image and applying (3),
we obtain
\[
  \nu(B)=\lim_m\nu(B[p^m])
       =\frac{\sum_\tau a_\tau}{r[K:\Q]}
       \ \leq\ 1/2 .                              \tag{6}
\]
Existence of the limit follows
from the local proposition
and bounded convergence.

We check the equality case.
If equality holds in (6),
every actual \(\mu_\tau\)
acts by a scalar weight on
\(U_{\mathbb C_p}\), by (3).
It preserves every
\(H\)-translate of the
Pl\"ucker line, hence every
\(H\)-conjugate of \(\mu_\tau\)
preserves \(P\).
Thus \(P\) is \(N\)-stable.
Conversely suppose \(P\) is
\(N\)-stable. Normality of
\(N\) implies stability of
every \(H\)-translate of
\(P\) under \(N\), and in
particular under \(\mu_\tau\).
The translates of the
Pl\"ucker line are therefore
contained in the union of
the projectivized \(\mu_\tau\)
weight spaces on \(U_{\mathbb C_p}\).
That union is finite and
its members are pairwise
disjoint closed spaces.
The image of the irreducible
connected algebraic group
\(H_{\mathbb C_p}\) by the
line orbit morphism is
irreducible, hence lies in
one weight space.
Because the translates
span \(U_{\mathbb C_p}\),
\(\mu_\tau\) acts by a scalar
weight on it.
This works for every
\(\tau\), giving equality
in (3) and (6).
This proves Theorem~\ref{main}.

\section{Rational-plane descent and the square criterion}

We first prove sufficiency of the plane condition
of Theorem~\ref{height}(1).
Under it, equality in (6) forces \(P\) to be
\(H\)-stable.
A sufficient condition for this plane condition
is equality of the two commutants:
take an \(N\)-equivariant
projector with image
\(P_{\overline{\Q}_p}\);
it exists since \(N\) is
reductive. It belongs to
\(\End_N(V_{\overline{\Q}_p})\),
which by assumption equals
the \(H\)-commutant.
Hence its image is
\(H\)-stable, giving the
same conclusion. The
auxiliary projector is not
asserted to be rational
over \(\Q_p\), nor to
come from an algebraic
cycle. The original
\(\Q_p\)-plane is invariant
under the actual Galois
matrices since its base
change is invariant.
The generic \(p\)-divisible
subgroup corresponds to
the saturated lattice
\(P\cap T_pA\) and the
subgroup \(P/(P\cap T_pA)\)
inside \(V/T_pA\).
Thus stability yields
descent of every finite level
to \(K\).
Conversely a \(K\)-defined
\(p\)-divisible subgroup
has a Galois-stable and
hence \(H\)-stable plane.
Accordingly, under either
gate (6) is equality
exactly for the
\(K\)-defined subgroups.

For the more specific row
criterion stated after Theorem~\ref{height},
\(\End(V_{\overline{\Q}_p})^N\)
is \(H\)-stable by normality,
and in any irreducible
\(H\)-row the \(N\)-invariant
space is either the whole
row or zero.
The entire row is \(N\)-trivial
exactly when its actual
labelled Hodge--Tate weights
all vanish, by the definition
of \(N\).
If every such row is
\(H\)-trivial, then
\(\End(V_{\overline{\Q}_p})^N
=\End(V_{\overline{\Q}_p})^H\),
as asserted.

We record the remaining
fixed-prime height argument
to specify exactly the input
being replaced in
Kisin--Mocz's Theorem 2.5.11
\cite[\S2.5]{KM}.
Suppose there are infinitely
many distinct finite
\(p\)-primary subgroups \(J\)
containing no nonzero
\(G_K\)-stable subgroup.
Select a sequence \(J_i\)
with heights
\(\operatorname{ht}J_i=\log_p
|J_i(\overline K)|\)
tending to infinity.
The filtration of
\cite[\S2.5.5 and Lemma 2.5.6]{KM}
has at most \(2g\) nonzero
uniform graded pieces, one for
each occurring rank.
Multiplication by appropriate
powers of \(p\) realizes
these pieces on generic
fibers as actual uniform
subgroups of \(J_i\).
The normalized slope
of each closure quotient
is no greater than the
slope of this corresponding
subgroup, by their
inequality (2.5.8).
Both heights and degree
are additive in the
filtration, so \(\nu(J_i)\)
is bounded by a
height-weighted average
of these slopes.

Pass to subsequences, for
each of the finitely many
ranks, so the levels of
its uniform subgroups
are bounded or tend to
infinity. The bounded-level
terms have bounded heights
and slopes in \([0,1]\);
their contribution to
the average tends to zero.
At every unbounded-level
rank, compactness of the
inverse limit of uniform
subgroups gives a further
converging subsequence
with limiting \(p\)-divisible
subgroup \(B_r\), whose
each fixed finite level is
eventually contained in
the corresponding uniform
subgroup of \(J_i\).
By \cite[Lemma 2.5.3]{KM}
the upper limit of the
slopes of this sequence of
uniform subgroups is at
most \(\nu(B_r)\).
No such \(B_r\) can be
\(K\)-defined: its first
nonzero finite level would
give an eventually contained
\(G_K\)-stable subgroup
of \(J_i\).
Thus under the plane condition
\(\nu(B_r)<1/2\) for every
unbounded-level term.
There is at least one
such rank. Taking the
minimum of the finitely
many positive deficits,
the bounded-level
contributions having
vanished in the average,
gives
\(\limsup_i\nu(J_i)<1/2\).
The height formula (5)
now implies
\(h_F(A/J_i)\to+\infty\).

Finally in an arbitrary
finite kernel \(J\)
let \(J_0\) be its
largest \(G_K\)-stable
subgroup (sum of all
stable subgroups).
The quotients \(A/J_0\)
have only finitely many
\(K\)-isomorphism classes
by Faltings's isogeny
finiteness theorem.
Over each representative
\(A'\), the remaining
kernel \(J/J_0\) contains
no nonzero \(G_K\)-stable
subgroup, as its
preimage would enlarge
\(J_0\).
A \(K\)-isogeny identifies
the rational Tate spaces
and all the actual
local tensor gradings.
In particular it identifies
\(H\), \(N\), and the
endomorphism gate; no
new reciprocal data for
\(A'\) are needed.
The preceding compactness
argument on \(A'\)
proves bounded-height
finiteness for these
remaining kernels.
There are only finitely
many representatives \(A'\).
This proves sufficiency in Theorem~\ref{height}(1).

\paragraph{Necessity of rational-plane descent.}
Suppose the plane condition fails, and let \(P\) be
an actual \(\Q_p\)-plane invariant under \(N\) after
scalar extension, but not under \(H\).
Let \(B\) be the corresponding \(p\)-divisible subgroup
of \(A[p^\infty]\).
By Theorem~\ref{main}, \(\nu(B)=1/2\).
For the converse implication we need a finite-level
bound, not just convergence:
\begin{equation}
                    \nu(B[p^m])\ \geq\ \nu(B)
                    \qquad(m\geq1).              \tag{7}
\end{equation}
We spell out this consequence of the local results
also in the semistable case.
At a local place above \(p\), use the notation
of Kisin--Mocz's Proposition 2.2.13 \cite{KM}.
The closure \(F_m\) of \(B[p^m]\) in the
semi-abelian model is quasi-finite flat.
The finite part of the \(p\)-power torsion
forms a genuine \(p\)-divisible group \(G\)
by their Lemma 2.1.4.
Let \(B_0\) be the \(p\)-divisible part of the
intersection of \(B\) with the generic fiber
of \(G\), of height \(r_0\), and let \(C_m\)
be the finite-flat closure of \(B_0[p^m]\)
in \(G[p^m]\).
It lies in the finite part \(F_m^\circ\).
The degree, that is, the normalized
cotangent-degree length, is unchanged
from \(F_m\) to \(F_m^\circ\), and by
finite-flat additivity
\[
             \deg(F_m)=\deg(F_m^\circ)
                                      \ \geq\deg(C_m).
\]
For \(r_0>0\), monotonicity and the limiting
formula of their Proposition 2.2.10 for the
genuine \(p\)-divisible ambient give
\[
        \deg(C_m)\geq m r_0\lim_j\mu(C_j)
                 =m\dim\bigl(T_pB_0\otimes\mathbb C_p
                                     \cap F_v^1\bigr).
\]
Their equality (2.2.16) identifies this
intersection with the one for \(B\).
If \(r_0=0\) the latter is zero and the
same bound is trivial.
Dividing by \(mr=\operatorname{ht}(F_m)\)
and averaging including Galois translates
gives (7), by their Proposition 2.2.13
and Lemma 2.3.4.
In particular no assertion that the full
semistable closure is finite flat is needed.

By (5) and (7) all the stable heights
\(h_F(A/B[p^m])\) are at most \(h_F(A)\).
If the geometric isomorphism classes were
finite, some \(A'\) would occur for
unboundedly many \(m\).
Composing each such quotient map with a
geometric isomorphism to \(A'\) gives
a homomorphism \(A\to A'\) with kernel
\(B[p^m]\).
The group \(\operatorname{Hom}_{\overline K}(A,A')\)
is finitely generated. All its generators,
and \(A'\), are defined over one finite
extension \(K'/K\). Thus the kernels
for these unbounded levels are all
\(G_{K'}\)-stable. Every fixed finite
level of \(B\) is obtained by taking
the corresponding torsion subgroup in
one of these higher levels, and is
also \(G_{K'}\)-stable.
Consequently \(P\) is stable under
\(G_{K'}\); this group's Zariski
closure is \(H\), since \(H\) is connected.
This contradiction proves necessity
in Theorem~\ref{height}(1).
In fact finiteness just at the single
weak height bound \(h_F(A/B[p^m])\leq h_F(A)\)
suffices for this direction.
It uses only actual rational planes.

\paragraph{Equivalence on the square.}
First \(N\) descends to \(\Q_p\):
the actual cocharacter classes are
transported by coefficient Galois
automorphisms, by functoriality
of the local Hodge--Tate comparison
and the rationality of \(V\).
All embedding labels, and all
algebraic conjugates, were included.
They therefore generate a
coefficient-Galois-stable algebraic
subgroup of \(H_{\overline{\Q}_p}\);
ordinary algebraic descent gives
the assertion. In particular its
commutant is the scalar extension
of the commutant over \(\Q_p\).
If the two commutants differ, an
actual element
\(u\in\End_N(V)\setminus\End_H(V)\)
over \(\Q_p\) exists.
Its graph in \(V\oplus V\) is
\(N\)-stable, but not \(H\)-stable.
The algebraic monodromy and the
HT normal subgroup for \(A^2\)
are the diagonal copies of \(H\)
and \(N\), by functoriality.
Necessity just proved contradicts
\(\mathcal N_p(A^2)\).
The same graph in the first two
coordinates works for every fixed
\(A^m\), \(m\geq2\); finiteness at
the single weak bound \(h_F(A^m)\)
already forces commutant equality.

Equality of the commutants implies
\(N=H_{\overline{\Q}_p}\) here.
Indeed if \(N\) omitted a simple
factor of the derived Lie algebra,
its simple ideal would be an
\(N\)-trivial actual submodule of
\(\End(V_{\overline{\Q}_p})\), not
\(H\)-trivial, a contradiction.
Hence \(N\) contains the derived
group and the quotient is a torus.
Any nontrivial character of
that quotient, over a finite
coefficient extension, would
give a rank-one de Rham
almost everywhere unramified
character of \(G_K\) with every
labelled HT weight zero.
This follows from the actual
tensor construction of the
local cocharacters.
Local algebraicity and ray
class finiteness, as used in
Lemma~\ref{mean}, give finite
image. This contradicts density
in the connected character
quotient. So the quotient
is trivial. Conversely
\(N=H_{\overline{\Q}_p}\)
trivially implies commutant
equality and, for every
diagonal power \(A^m\),
the plane condition of the
first part. This proves
Theorem~\ref{height}(2).

The premises also persist
under finite base extension
once \(H\) is connected:
the connected algebraic
envelope does not change,
and all labelled cocharacters
on the extension are
functorially obtained by
restriction at the local
embeddings, with lifts
of every old label.
Their union of \(H\)-conjugacy
classes generates the
same \(N\).
This justifies the finite
base enlargements in
the height argument,
without a descent claim
to a smaller disconnected
base.

\section{The single-copy criterion}

We prove part (3) of Theorem~\ref{height}.
First work over a finite extension \(F/\Q_p\), with
a connected reductive \(F\)-group \(H\) faithfully
represented on \(V\), and a connected normal
subgroup \(N\). Write the rational commutant
\[
E=\End_N(V)=\prod_i M_{m_i}(D_i),
\]
where each \(D_i\) is a finite-dimensional division
algebra with centre a finite extension of \(F\).
Here the decomposition is \emph{over \(F\)}, not
over an algebraic closure.

Every \(N\)-stable \(F\)-plane is \(H\)-stable if and
only if every idempotent of \(E\) commutes with \(H\).
Indeed, \(N\) is reductive, so its representation is
semisimple and each of its invariant \(F\)-subspaces
is the image of an equivariant \(F\)-projector.
In the other direction both the image and kernel of
each idempotent are stable under \(N\); if both are
stable under \(H\) the idempotent commutes with \(H\).
Connectedness of \(H\) fixes the primitive central
idempotents of \(E\) under the algebraic conjugation
action, since it normalizes \(N\). In any matrix block
\(M_m(D)\), \(m\geq2\), the idempotents \(e_{ii}\) and
\(e_{ii}+a e_{ij}\) (\(i\ne j\), \(a\in D\)) generate the
entire algebra: their differences supply \(a e_{ij}\),
and multiplication by \(e_{ji}\) gives \(a e_{ii}\).
In a division block the only idempotents are \(0,1\).
This proves the claimed exact commutant test.

Assume now that the plane condition holds. Any
omitted almost-simple \(F\)-factor \(S\) of
\(H^{\rm der}\) is \(F\)-anisotropic. In fact its
Lie algebra is an omitted ideal centralizing
\(\operatorname{Lie}(N)\) and hence centralizing
the connected group \(N\) in this representation.
If \(S\) were \(F\)-isotropic, choose a nonzero
\(F\)-rational element \(x\) of the Lie algebra
of the unipotent radical of a proper \(F\)-parabolic
of \(S\). It acts as a nonzero nilpotent operator,
by faithfulness and unipotence. The proper,
nonzero \(F\)-plane \(P=\ker x\) is stable under
\(N\). By assumption it is stable under \(H\).
An \(H\)-equivariant complement to \(P\) is then
available by reductivity. On that complement \(x\)
is both nilpotent and injective, a contradiction.
Here factors are understood up to central isogeny:
the omitted factors are those whose nonzero
simple Lie ideals are not in \(\operatorname{Lie}(N)\).
No choice of a split absolute root datum over \(F\)
is needed.

Return to the abelian variety and \(F=\Q_p\).
The subgroup \(N\) descends to \(F\) as proved
in Section~4. Apply the exact algebraic test
to the plane criterion in Theorem~\ref{height}(1).
Moreover \(H/N\) has trivial torus quotient
whether or not the height property holds: apply
the rank-one argument in Section~4 to the torus
\(H/(NH^{\rm der})\). A nontrivial character would
have all labelled Hodge--Tate weights zero and
finite image, contradicting density. Thus if
\(\mathcal N_p(A)\) holds, the possible remaining
quotient \(H/N\) is semisimple and anisotropic.
When no anisotropic almost-simple \(F\)-factor of
\(H^{\rm der}\) exists, the omitted Lie ideal
argument forces \(H^{\rm der}\subseteq N\) and then
\(H/N=1\).

In particular the hypothesis on the derived
factors holds whenever \(H\) is quasi-split.
Hui--Larsen \cite[Theorem~1.3(a)]{HL} give an
unramified connected algebraic monodromy group
at all sufficiently large coefficient primes for
the cohomology of an abelian variety. Apply this
to \(H^1\), dualizing for the homological
representation. The earlier number-field
hyperspecial result of Wintenberger is recalled
in their \S1.1. The connected group is unchanged
by the finite base extensions used here. Thus
for a fixed \(A/K\) and each sufficiently large
\(p\), \(\mathcal N_p(A)\) is equivalent to
\(\mathcal N_p(A^2)\) and to actual Hodge
generation at that prime. As in the square
criterion, finiteness even at the single weak
height bound \(h_F(A)\) implies the plane condition.
This proves part (3).
It is an equivalence at each prime, not a
claim that either side holds unconditionally
or that heights can be bounded uniformly
across a varying set of primes.

\medskip
\noindent\textbf{An abstract limitation at an anisotropic factor.}
This is a group-theoretic example, not an arithmetic
compatible system or an abelian variety.
Take a quaternion division algebra \(D/F\),
\(W=F^2\), and \(V=D\otimes_F W\).
Let \(H\) be the faithful image of
\[
D^\times\times{\rm SL}_1(D)\times\GL(W),
\qquad (a,b,g)(x\otimes w)=axb^{-1}\otimes gw,
\]
where the second factor acts on the right.
Let \(N\) be the image with the second factor omitted.
The alternating form given by the polarized
reduced norm of \(D\) tensor the standard
alternating form of \(W\) has similitude
\({\rm Nrd}(a)\det(g)\).
The connected reductive group \(H\) acts
absolutely irreducibly (after splitting \(D\),
the three standard two-dimensional factors
give their external tensor product).
The two commutants are respectively
\[
\End_N(V)=D^{\rm op},\qquad \End_H(V)=F.
\]
The \(N\)-module is irreducible over \(F\), since
it is semisimple with division commutant.
Hence every \(N\)-stable \(F\)-plane is \(H\)-stable,
but the omitted right factor is genuine and anisotropic.

Over an algebraic closure, the cocharacters
represented by \(({\rm diag}(t,1),1,1)\) and
\((1,1,{\rm diag}(t,1))\) have weights \(0,1\)
with equal multiplicities and similitude \(t\).
Their conjugates generate \(N\); the classes are
stable under coefficient Galois action.
Thus even this symplectic, two-weight
representation shape is insufficient as an
abstract single-copy criterion for generation.
On \(V\oplus V\) the commutant becomes
\(M_2(D^{\rm op})\), and the exact idempotent
criterion detects the omitted factor again.
We have not established that this kind of
omission is possible for the actual Tate group
of an abelian variety, nor that geometry rules
it out at all small primes.

\section{The finite conditional reciprocal input}\label{reciprocal}

The accompanying note
\cite{Companion} provides
the zero-Hodge-profile row
test in Theorem~\ref{height}
for a rational pure
geometric compatible
family at the reference
prime. Here it suffices
to apply that test to the
actual word \(\End(V)\).
We summarize the data
and the key argument.
Choose a good auxiliary
place \(v\nmid p\)
with maximal Frobenius
torus in \(H\), and
let \(q\) be its residue
characteristic.
Require actual
cofinite forward
unitary cuspidal
matches of all absolute
irreducible rows of
the weight-zero endomorphism
word at the reference
comparison, exact also
at \(v\).
Use the same actual
word at the auxiliary
coefficient prime \(q\);
choose one comparison
for each finite place
above \(q\) of the
whole word's polynomial
splitting field at \(v\).
At each such comparison
require actual forward
cofinite cuspidal
matches, the zero-profile
implication for rows
with the same cusp,
and at \(v\) the exact
matching of the linear
crystalline Frobenius.

The rational whole-word
polynomial is the same
in all comparisons.
Isobaric strong multiplicity
one \cite[Theorem 4.4]{JS}
identifies the multiset
of actual row cusps,
including multiplicities.
A reference row with
all labelled weights
zero has an actual
crystalline row of
zero profile at each
of the designated
comparisons.
Weak admissibility
gives all Newton slopes
zero; exact matching
at the auxiliary place
therefore makes
each eigenvalue of
the reference row at
\(v\) a unit at every
valuation above \(q\).
The eigenvalues are
ratios of pure
mother roots, already
units at the other
finite places and of
complex absolute
value one.
Kronecker's theorem
gives roots of unity
at this single place
(the classical integrality
argument, compare
\cite[Lemma 2.2]{KW}).
The maximal Frobenius
torus of the actual
connected group thus
acts trivially on
the row, since a
power of its generating
semisimple Frobenius
acts trivially.
Normality of its kernel
implies that the
entire connected group
acts trivially.
This is exactly the
row condition following
Theorem~\ref{height}.

These are genuine
additional reciprocal
comparison hypotheses,
not consequences of
cofinite matching
alone. One relies
in particular on
the exact auxiliary
crystalline equality
at its own coefficient
characteristic,
the actual zero-profile
comparison and covering
every needed finite
valuation. No matches
for the exterior
words used in the
height argument are
required: the mean-weight
identity applies to
their actual orbit
spans without reciprocity.
The row condition alone
supplies the commutant
gate and thus the height
sufficiency argument.
For the equivalence with
generation, the torus
step was explained above.

\section{Prior scope}

Our argument uses the
mean-weight relation
\cite[Proposition 1.2]{Bellaiche},
not a conjectural
reflection of the full
Hodge weight multisets.
The use of a Pl\"ucker
span and the fixed-prime
slope method are not
new: in addition to
\cite[\S\S2.4--2.5]{KM},
compare Lin
\cite[Proposition 5.4.8,
Theorem 6.0.1,
\S6.4.9--12 and (6.32)]{Lin}.
The latter treats
Kato--Koshikawa heights,
using paired
cocharacters and
additional motivic
and adelic hypotheses.
We do not transfer
that broader motivic
height theorem.
The substitution here
is the classical
determinant mean on
an actual arithmetic
orbit span for the
paired-cocharacter
inequality, together
with the \(N\)-stability
equality criterion,
the rational-plane converse,
the square equivalence and
its single-copy refinement using
the old large-prime theorem of Hui--Larsen \cite{HL},
and the conditional
endomorphism test.
Kisin--Mocz themselves
already singled out
generation by actual
Hodge cocharacters
in their introduction;
we give a different
conditional route from
the stated reciprocal
inputs, not a claim
of priority for the
group generation
condition.

In particular there
is no claim that these
conditional inputs
are logically weaker
than the Mumford--Tate
conjecture, nor that
the necessary reciprocal
matches exist in
general. There is
no varying-prime
uniformity or assertion
of the full Northcott
property beyond the
specified fixed-\(p\)
class. An independent
Mumford--Tate theorem
would already imply
the stronger result
of Kisin--Mocz by
their prior argument.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT was used extensively for literature searches,
formulation of the results, proof development, drafting and revision.
The mathematical arguments and text were generated primarily by AI.
Separate AI-assisted checks do not constitute human peer review
or formal proof verification.

\end{document}